\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,bm,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Counting Particles Proves McCoy and Wu's (1978) Leading Airy Mass Law at Every Fixed Level of the Ordered Planar Ising Scaling Limit},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\numberwithin{equation}{section}
\renewcommand{\paragraph}[1]{\par\medskip\noindent\textbf{#1}\enspace\ignorespaces}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}

\newcommand{\cK}{\mathcal K}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\Tr}{Tr}

\title[The McCoy--Wu mass law at every fixed level]{Counting Particles Proves McCoy and Wu's (1978) Leading Airy Mass Law at Every Fixed Level of the Ordered Planar Ising Scaling Limit}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25646086}{December 26, 2026, 03:55 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/JLPDQ.NZZWL}{mathpreprints.org/JLPDQ.NZZWL}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
In the McCoy--Wu picture, a weak magnetic field confines pairs of domain
walls in the ordered planar Ising model. We prove the leading mass formula for
every fixed particle index in the scaling limit, counting multiplicities.
The scaled mass shifts converge to the successive Dirichlet Airy
levels, each eventually represented by a single particle in its own
fixed small neighbourhood. Previous work gave upper bounds at all
fixed levels and equality at the lowest. To obtain the reverse bounds
we count states per unit length. An estimate for two distant excitations
gives an approximately subadditive local trace. Its comparison with a
strip heat kernel retains the exact contribution of the free centre
coordinate and excludes additional particles in the scaling window.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/JLPDQ.NZZWL}{mathpreprints.org/JLPDQ.NZZWL} and \href{https://github.com/david44hello/paper_planar-ising-particle-counting-mass-law/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-26, 03:55 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25646086}{doi:10.5281/zenodo.25646086} (latest \href{https://doi.org/10.5281/zenodo.25646085}{25646085}) \textperiodcentered{} \href{https://github.com/david44hello/paper_planar-ising-particle-counting-mass-law/tree/v1}{GitHub v1}
\item \textbf{2026-12-26, 17:15 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25662410}{doi:10.5281/zenodo.25662410} \textperiodcentered{} \href{https://github.com/david44hello/paper_planar-ising-particle-counting-mass-law/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\urlstyle{same}Lean~4 source: \url{https://github.com/david44hello/paper_planar-ising-particle-counting-mass-law/tree/main/lean}}
\setcounter{footnote}{2}

\section{The mass spectrum in a weak field}

\begin{itemize}[leftmargin=*]
\item We prove the leading weak-field mass shifts predicted by
McCoy and Wu \cite{McCoyWu} at all fixed levels, with no extra
particle species on this scale. Known before were the upper bounds
at all fixed levels \cite{PartN} and equality for the lightest
particle \cite{PartP}. We prove matching lower bounds at every higher
fixed level and the eventual count with multiplicity in the scaled
intervals of Theorem~\ref{main:airy}.
\item We obtain a sharp density bound by comparing the infinite-volume
spectral projection with the spectrum on a single strip of growing width.
This counts particles regardless of their coupling to the spin field.
\end{itemize}

Consider the nearest-neighbor Ising model on $\Z^2$ with spins
$\sigma_x=\pm1$ and weight proportional in finite volume to
$\exp(\beta\sum_{x\sim y}\sigma_x\sigma_y+h\sum_x\sigma_x)$,
where each bond occurs once. Take the infinite-volume state at
\[
 \beta=\tfrac12\log(1+\sqrt2)+R^{-1},\qquad h=uR^{-15/8},\qquad u>0.
\]
At fixed $u$ let $R\to\infty$ through integers. The fields
$X_R(f)=R^{-15/8}\sum_{x\in\Z^2} f(x/R)\sigma_x$ for smooth compactly
supported $f$ have a Euclidean scaling limit determining a relativistic
theory in one space dimension \cite[Theorem 8.1]{PartFour}.
Let $H$ and $P_{\rm sp}$ denote the Hamiltonian and spatial momentum,
and $M=(H^2-P_{\rm sp}^2)^{1/2}$ the mass operator. A particle means
one irreducible summand of the connected Poincar\'e representation
on a positive mass eigenspace. We use the constants
\[
 \kappa=4,\qquad \mu=2\kappa=8,\qquad \mathsf M_0=(8\sqrt2)^{1/8}
\]
which are respectively the zero-field interface mass, two-wall threshold
and spontaneous magnetization in these units \cite[Proposition 2.1]{PartN}.
On the orthogonal complement of the vacuum the spectrum of $M$
up to $2\mu$ consists of finitely many isolated masses strictly above
$\mu$, with finite particle multiplicity \cite[Theorem 1.1(i)]{PartN}.
We list only the particle masses strictly below $2\mu$ in nondecreasing
order as $m_j(u)$, repeating each according to its particle multiplicity.
This includes every bounded window of scaled shifts for small enough $u$.

Let $-z_j$ be the negative zeros of the Airy function $\mathrm{Ai}$,
ordered by $0<z_1<z_2<\cdots$. Write
\[
 \lambda_j=z_j(2\mathsf M_0)^{2/3}\kappa^{-1/3}.
\]
These are the eigenvalues of $-\kappa^{-1}d^2/dy^2+2\mathsf M_0 y$
on $y>0$ with Dirichlet condition at zero, by rescaling the Airy equation.

\begin{theorem}\label{main:airy}
For every fixed positive integer $j$, the $j$th particle exists
below $2\mu$ for all sufficiently small $u>0$, and
\[
 \lim_{u\downarrow0}\frac{m_j(u)-\mu}{u^{2/3}}=\lambda_j .
\]
Every fixed initial segment of this list consists of simple particle
masses for all sufficiently small $u$. In any fixed bounded interval
whose endpoints avoid the $\lambda_j$, the number of scaled mass
shifts, counted with multiplicity, eventually equals the number of
$\lambda_j$ in that interval.
\end{theorem}

Here simplicity refers to the number of particle species.
Spatial momentum still varies continuously. McCoy and Wu
\cite{McCoyWu} predicted the breakup of the zero-field cut of the
spin two-point function into poles. In this picture the two walls
have rest energy $2\kappa$, and the leading magnetic contribution
to the energy of a reversed interval of length $r$ is $2\mathsf M_0 u r$.
The relative coordinate of the two walls then has the Airy scale
$r\asymp u^{-1/3}$. For the physical expansions and the analysis
of the two-quark equation see \cite{FZ,Rutkevich}.
Theorem~\ref{main:airy} concerns the entire low particle spectrum
of the field theory. Visibility of each level as a pole of the
spin correlation function requires additional information on the
matrix elements.

Existence and the upper bounds in Theorem~\ref{main:airy} were proved
in \cite[Theorem 1.1(v)]{PartN}. The lowest mass was determined to
this order in \cite[Theorem 1.1]{PartP}, which left matching lower
bounds for the excited masses open. We use the strip estimates of
\cite[Section 2]{PartP}. Even for the first mass the passage to the
whole plane here is different. A strip wide compared to $u^{-1/3}$
contains many energies due to motion of the centre of a single
pair. Thus the second strip energy need not detect the second mass.
Instead, a mass $m<a$ supplies $\sqrt{a^2-m^2}/\pi$ states per unit
length below energy $a$. We bound the sum of these contributions
with the sharp constant. The known upper bounds on the masses
already supply enough states to saturate it.

Section~\ref{mix:sec} develops quantitative estimates as $u\downarrow0$
from the planar mixing argument of \cite{PartFour} and the treatment
of exceptional boundary values and separated excitations
in \cite{PartEight}. Section~\ref{trace:sec}
uses them to reduce the density bound to a finite interval.
Section~\ref{strip:section} counts levels on a strip, and
Sections~\ref{cmp:sec} and~\ref{finish} compare the two counts
and identify the masses. Unless specified, $C,c>0$ may change
between occurrences and are independent of small $u$ and sufficiently
large $R$, where the threshold for $R$ may depend on $u$.
\section{Uniform estimates on a row in a weak field}\label{mix:sec}

We work on $R^{-1}\Z^2$ at $\beta=\beta_c+1/R$ and field $uR^{-15/8}$,
$0<u\le1$. We use the maximum norm and write $Q_r(x)$ for a square
of radius $r$ and $\partial Q_r(x)$ for its outer vertex boundary.
Squares are axis-parallel, and a unit patch (unit square) consists of the sites in
a square of side one. The law of a row is $\pi_R$, $\cK_R=L^2(\pi_R)$,
and $E_I$ denotes
conditional expectation given the spins on $I$ in that row. We use the
reversible row semigroup $e^{-tH_R}$ at lattice times and write
$P_R(y)=\one_{(0,y]}(H_R)$. Put
\[
 a_u(p)=u^{-21/20}+\log(2+p).
\]
The distinction between a large initial distance and the subsequent
rate of decay matters here. We need an exponential rate independent of $u$.

\begin{theorem}\label{mix:main}
There are $c,C>0$ such that for all sufficiently large $R$ the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The row gap is at least $7$. Suppose $U$ is covered by $p$ unit
squares and $V$ has distance at least $d\ge C a_u(p)$ from $U$. Then
\begin{equation}\label{mix:ratio}
 \left|\frac{\Pp(\sigma_U=\xi,\sigma_V=\zeta)}
 {\Pp(\sigma_U=\xi)\Pp(\sigma_V=\zeta)}-1\right|\le C e^{-cd}
\end{equation}
for all assignments. For infinite $V$ this means a bound on the density
almost everywhere.
\item Let $I$ be an interval of length $L$. For $t\ge C a_u(L)$ the
kernel of $e^{-tH_R}E_I$ with respect to $\pi_R$ is bounded by $2$.
If also $s\ge C a_u(L)$ and $I^s$ contains the $s$-neighbourhood of $I$, then
\begin{equation}\label{mix:hs}
 \|(1-E_{I^s})e^{-tH_R}E_I\|_{\mathrm{HS}}\le C e^{-cs}.
\end{equation}
\item Let $J=A\cup B$ be an interval of length $L$, with $A,B$ its left
and right subintervals overlapping by $d\ge C a_u(L)$. Then
\begin{equation}\label{mix:ends}
 \|(E_J-E_A)(E_J-E_B)P_R(9)\|\le C e^{-cd}.
\end{equation}
\end{enumerate}
\end{theorem}

\subsection{From the row gap to uniform mixing}

On a strip with plus boundaries and zero field the row gap is at least
$2\kappa_R$, where $\kappa_R=2R(\beta-\beta^*)\to4$ and
$\beta^*=\frac12\log\coth\beta$ is the dual coupling.
Indeed the sector is even and every single mode
has energy greater than $\kappa_R$ \cite[Lemma~2.2]{PartP}. Thus the
covariance of two spins at time separation $t$ is at most $e^{-2\kappa_R t}$.
Pass to the infinite plus state by increasing the strip width, and then
increase the field to $uR^{-15/8}$ by the GHS inequality \cite{GHS,Lebowitz}
(equivalently, increase the field before taking the limit).
This gives the same bound in the unique positive-field state.
For the association argument see \cite[proofs of Lemmas 3.3 and 4.3]{PartN}
and \cite[Section 8.4]{PartFour}.
For each real cylinder function $f$, a finite positive linear combination
$F$ of its spins makes $F\pm f$ increasing. Association applied to
$F+f$ and the translate of $F-f$, and conversely, bounds the time
covariance of $f$ by that of $F$. The spectral theorem on centred
cylinder functions and density give the asserted gap.

We take finite sets in all assignment and cross ratio tests, including
the pinned set and the sets in the suprema below. For disjoint
$U,V$ and a fixed assignment $n$ elsewhere, let $p_n(\xi,\zeta)$
be the conditional joint probability of assignments on $U,V$.
Write $\Gamma_n(U,V)$ for the maximum over $\xi,\xi',\zeta,\zeta'$ of
\[
 \left|\log\frac{p_n(\xi,\zeta)p_n(\xi',\zeta')}
 {p_n(\xi,\zeta')p_n(\xi',\zeta)}\right|.
\]
It is attained at the
constant signs by \cite[\S3.1]{PartEight}, and bounds the absolute
log density relative to the conditional marginals by averaging.
We use repeatedly the bound
\begin{equation}\label{mix:local}
 \Gamma_n(U,V)\le C_0,\qquad
 U\subset Q_r(x),\quad R^{-1}\le r\le1,\quad
 \operatorname{dist}(U,V)\ge r/2,
\end{equation}
from \cite[Proposition~7.4(i)]{PartFour}. All pins are omitted from
the sets being tested.

Let $Y(s)$ be the supremum of the left side of \eqref{mix:ratio} for
one unit patch, distance at least $s$ and constant signs on both sets.
Let $K(s)$ denote the analogous supremum for two unit squares
at distance at least $s$ from each other.
Allowing general assignments costs at most a constant factor when
$Y(s)$ is small, by the cross ratio bound. We have
\begin{equation}\label{mix:two}
 K(s)\le Ce^{-7s},\qquad s\ge1 .
\end{equation}
Indeed, use as time the coordinate separating the squares by at least $s$.
For $s\ge4$ insert two rows between them, each one unit (rounded up)
from the corresponding square. The conditional densities of the rows
given the respective assignments are bounded by $e^{C_0}$ by
\eqref{mix:local}. By the Markov property the ratio minus one is the
inner product of the centred densities with the row semigroup across
the remaining gap. For bounded $s$ use \eqref{mix:local} directly.

Here are the uniform constants in the starting bound
$Y(s)\le C/(us)^2$ for $s\ge C/u$. In the proof of
\cite[Proposition~7.6]{PartFour}, fix the cell radius and tilt constants
of its Lemma~7.5 by taking the upper field parameter there equal to one.
In step 1 the boundary layer costs at most $Cus$ and the inner ring
at most $Cs$ in the logarithm of the partition function ratio.
Division by $u/2$ bounds the total influence $I_{u/2}$ by $Cs/u$.
In step 2 summing the cell recursion (7.3) and averaging over order
$s$ disjoint rings therefore gives one ring with log influence at
most $C/u$. Step 3 divides by $u/2$ once more, giving total influence
at most $C/u^2$ in the inner square. Translation averaging in step 4
divides this by $s^2$, and the geometric iteration in step 5 adds at
most $Ce^{-cs}$. The passage to both signs in the proof of
\cite[Theorem~7.7, (7.6)]{PartFour} uses only \eqref{mix:local}
and smallness of this last bound. Changing between Euclidean and
maximum distances costs a fixed factor.

Following the iteration in \cite[Corollary~6.3]{PartFour},
use \cite[Theorem~6.1]{PartFour} with fixed small $\theta>0$ and
$r=s/2-3$, in the maximum norm (the separating square is covered by
$O(r)$ patches at distance at least $r$ from the central patch).
By \eqref{mix:two},
\[
 Y(s)\le C_1 e^{-c_1s}+C_1 Y(s/2-3)^2 .
\]
This gives $Y(s)\le Ce^{-cus}$ for $s\ge1$. Indeed, for $Z(x)=2C_1Y(x-6)$ the recursion
is $Z(x)\le C_2e^{-c_1x}+\frac12 Z(x/2)^2$.
Choose $M$ large so $Z\le1/2$ on $[M/u,2M/u]$, then choose $c>0$
small so $Z(x)\le e^{-cux}$ there. Take $M$ large enough initially
that the first term is at most $\frac12 e^{-c_1x/2}$ for $x\ge M/u$.
Then $c\le c_1/2$ gives the assertion by induction for $x\ge M/u$.
Below this range use \eqref{mix:local}.

We record the separator argument used twice below. Suppose $U$ is
covered by $p$ unit squares, with centres chosen within distance two
of $U$, and $\operatorname{dist}(U,V)\ge d$. Around these centres take
the union of squares of radius $d/3$ and let $S$ be its outer vertex
boundary, including the boundaries of holes. It separates $U$ from $V$
and can be covered by $Cpd$ unit patches $b_j$ at distance at least $d/5$
from both. Pin any part of $U$, with values $n$. If
$Y(d/6)$ is small, then $\Gamma_n(b_j,V)\le CY(d/6)$, by applying
the unpinned estimate to $b_j$ against the pins together with $V$.
By \cite[Lemma~3.2(iv)]{PartEight}, the total variation distance of
the laws on $S$ under any two assignments on $V$ given $n$ is at most
$\sum_j\Gamma_n(b_j,V)$ (compare each to the plus assignment).
For any piece $B$ of the remaining part of $U$ in one patch, the
conditional probability of $B\xi$ given $n,\sigma_S$, divided by
its probability given $n$, is bounded by $e^{C_0}$ by \eqref{mix:local}.
Averaging it against these laws and using separation bounds the
conditional relative error for $B$ by $CpdY(d/6)$. Thus by revealing
$U$ one piece at a time the absolute log density is at most
\begin{equation}\label{mix:many}
 C p^2 d\,Y(d/6)
\end{equation}
whenever this expression is sufficiently small.

We adapt the martingale argument of
\cite[proof of Proposition~8.2, step 4]{PartFour}, using
\eqref{mix:many} to bound the density on the full separator.
Take a unit patch $b$ and a set $V$ at
distance $s$ from it. Cover the boundary of the square of radius $s/2$
about its centre by $q\le Cs$ patches, and let $U$ be their entire
union. Apply \eqref{mix:many} to $U,V$ with $d=s/3$.
For $s\ge C u^{-21/20}$, $Cs^3 e^{-cus}$ is uniformly small, so the
density on $U$ given $V+$ or $V-$ is bounded by $2$. This uses
the estimate on the entire separator before any of it is revealed.
Given the patches successively, let $\varphi_j$ be the conditional
probability of the chosen constant assignment on $b$, divided by its
unconditional probability. By the pin inequality
\cite[(6.1)]{PartFour} and \eqref{mix:two},
$\E|\varphi_j-\varphi_{j-1}|\le 2K(s/3)$.
Since $U$ separates, the desired ratio is the mean of $\varphi_q$
given the assignment on $V$. Hence $Y(s)\le4q K(s/3)\le Ce^{-cs}$.
Now \eqref{mix:many} gives \eqref{mix:ratio}, also for infinite $V$
by martingale convergence. This proves part (i).

\subsection{Conditioning on one or two rows}

We give the planar version of the argument in \cite[\S3]{PartEight}.
The intersection of a transverse side of a square with a row is a point,
so any positive power in the small-square bound suffices.

\begin{lemma}\label{mix:pins}
Suppose $U$ is covered by $p$ unit squares each meeting it,
$\operatorname{dist}(U,V)\ge D\ge C a_u(p)$, and the pins are in
at most two rows. Fix the finite pin set and the covering first.
There is an event $\mathcal B(U,D)$ depending only
on the pins at distances between $D/5$ and $4D/5$ from the set of
centres, independent of the choice of $V$, such that
\[
 \Gamma_n(U,V)\le Ce^{-cD}\quad(n\notin\mathcal B(U,D)),\qquad
 \Pp(\mathcal B(U,D))\le Ce^{-cD}.
\]
If the pinned rows are at times $0,T$ with $T\ge0$ (either may
be omitted), $f\in P_R(9)\cK_R$ and $J$ is any set in the row at
time zero, then
\begin{equation}\label{mix:bad}
 \E[\one_{\mathcal B(U,D)} |(E_J f)(\sigma_{(0)})|^2]
 \le Ce^{-cD}\|f\|^2 .
\end{equation}
\end{lemma}

\begin{proof}
First, \eqref{mix:local} implies for some $\alpha>0$ that
\[
 \Gamma_n(B,V)\le Cr^\alpha\quad
 (B\subset Q_r(x),\ R^{-1}\le r\le1,\ \operatorname{dist}(B,V)\ge1/2).
\]
For small $r$, use the successive boundaries of squares of radii
$4r,4^2r,\ldots$ up to $1/8$. Given the first boundary and $n$, the
probability of any assignment on $B$ relative to its probability given
$n$ is between $e^{\pm C_0}$. Each subsequent conditioning averages
this function by the Markov property. Every such transition law
dominates $e^{-C_0}$ times the marginal on the preceding boundary
given $n$, by \eqref{mix:local} with radius enlarged by one lattice step.
Thus each averaging contracts the oscillation by $1-e^{-C_0}$.
Conditioning on $V$ averages the final function. Taking logarithms
and forming cross ratios proves the claim. For the remaining radii
use \eqref{mix:local}.

Fix a box $Q=Q_l(x)$, $l\ge C u^{-21/20}$, and use the pins in it
only. Choose $\rho\in\{2,5/2,3\}$ so both horizontal sides at heights
$x_0\pm\rho$ stay at distance at least $1/5$ from the pinned rows.
Each row excludes at most one choice. Write $S_x=\partial Q_\rho(x)$,
$V_x=\partial Q$, and let $\tau_x$ be the maximal total variation
distance of the laws on $S_x$ for two assignments on $V_x$, given
these pins. In \cite[Lemma~3.4]{PartEight} the quantity bounded by
a defect function is $\tau_x^2$. In the plane we can bound $\tau_x$ itself by
a nonnegative difference $\omega_x=\Phi^+-\Phi^-$ of increasing
functions of the pins, with size
\[
 |\omega_x|_*=\E[\Phi^+\mid V_x+]-\E[\Phi^-\mid V_x-]\le C e^{-a l}
\]
for an absolute $a>0$. Here and below $V_x\pm$ fixes all outer
boundary spins to the indicated sign.

Here $n$ denotes only the pins inside $Q$, so that $V_x$ in this
test is entirely free for either assignment.
Cover the unpinned sites of $S_x$ by pieces $b_j$ in squares
of radii $r_j\in[R^{-1},1]$, with each $b_j$ at distance at least
$r_j/2$ from the pins and from $V_x$. There are $O(1)$ pieces per dyadic scale.
On vertical sides, group sites by dyadic distance to the nearer
row, using singletons at distance at most one lattice step, including
unpinned sites on the rows. On horizontal sides a bounded number
of pieces suffices. By the label estimate used above,
$\tau_x\le\sum_j\Gamma_n(b_j,V_x)$. The pieces with $r_j<e^{-l}$
cost at most $Ce^{-\alpha l}$ in all by the small-square bound.
For each other piece put
\[
 F_j^\pm(n)=\frac{\Pp(b_j+\mid n,V_x\pm)}{\Pp(b_j+)}
             -\frac{\Pp(b_j-\mid n,V_x\pm)}{\Pp(b_j-)} .
\]
Both functions are increasing and $F_j^+\ge F_j^-$.
All four quotients are bounded below by $e^{-C_0}$, so
$\Gamma_n(b_j,V_x)\le e^{C_0}(F_j^+-F_j^-)$ by taking the logarithms
at the extremal signs. The size of this difference is at most
$Ce^{-cl}$ by averaging out the pins given the respective boundary
and using part (i). Summing the $O(1+l)$ differences with these
weights and adding the constant for the remaining pieces gives $\omega_x$.

We use the separators and the weighted exceptional-set argument
of \cite[Propositions~3.6 and 3.7]{PartEight}.
Take $l=\delta D$ with $\delta\le1/64$ to be fixed. Call $x$ bad
if $\tau_x>e^{-al/2}$. This is impossible when $Q_l(x)$ contains
no pins, for then $\omega_x$ is constant. Form $m=\lfloor1/(16\delta)\rfloor$
separators as in the proof of \eqref{mix:many}, with radii
$D/4+4il$, $1\le i\le m$. Cover each with at most $CpD$ patches
centred at sites on it. Let $\mathcal B(U,D)$ mean that every separator
has a bad centre. All their boxes lie in the stated range of distances.

On a separator with no bad centre the log cross ratio of each patch
against $V$ is bounded by $C e^{-al/2}$ even after pinning any further
spins on $U$. Indeed the pins inside the corresponding box do not
change. The laws on $S_x$ are mixtures over the assignments on $V_x$,
and the relative density of a patch assignment given $S_x$ and the
pins is bounded by \eqref{mix:local}. This is the argument of
\cite[Lemma~3.5]{PartEight}. The same proof as for \eqref{mix:many}
now gives $C p^2 D e^{-al/2}$ for the log cross ratio, which suffices
by choosing the constant in the threshold for $D$ after $\delta$.

For completeness we track the decay exponent of the exceptional set.
Its indicator is bounded by a sum over choices of one centre per
separator whose box meets the pins, of products of $e^{al/2}\omega_x$.
The boxes in each product are separated by more than one lattice step,
since distance to the set of centres is $1$-Lipschitz and the separator
radii differ by at least $4l$.
The product estimate \cite[Lemma~3.3]{PartEight} applies in any
dimension. Conditioning on any set of spins bounds a product above
by a product of new nonnegative differences of the same sizes, on
the same boxes, depending only on the conditioned spins inside them.
Indeed one first fixes all exterior spins, uses independence inside
the boxes and bounds the means of the two increasing functions by
using respectively plus and minus boundary values. Averaging the
new functions at those same boundary values preserves their sizes.
Consequently if $w$ is obtained from $w_0$ by successive conditional
expectations and $w_0$ depends only on spins outside all the boxes
in the sum, then
\[
 \E[\one_{\mathcal B(U,D)}|w|^2]\le
 (CpD e^{-al/2})^m\,\E|w_0|^2\le e^{-aD/128}\E|w_0|^2 .
\]
In fact Jensen's inequality moves each conditioning from the squared
function to the product, and conditioning finally on the exterior
leaves just the product of sizes. We used $m\ge1/(32\delta)$ and
$CpD\le e^{al/4}$. Taking $w_0=1$ proves the probability bound.
For \eqref{mix:bad} take $t$ rounded up from $3l$ to a lattice time
and $w_0=(e^{tH_R} f)(\sigma_{(-t)})$. All boxes in the sum meet
pins at nonnegative times, hence miss this row. Conditioning on the
row at zero and then on $J$ gives the required $w$. Since
$\E|w_0|^2\le e^{18t}\|f\|^2$, it suffices to fix
$72\delta<a/256$. For an infinite exterior set $V$ we use only
the resulting density estimate almost surely. Indeed, apply the
bound to increasing finite subsets of $V$ and use martingale
convergence for each assignment on the finite set $U$. The same
exceptional event works at every step.
\end{proof}

\subsection{The kernel and two separated ends}

For (ii) we adapt the locality argument of \cite[Lemma~6.1]{PartEight}
to kernels. Write $k(x,z)$ for the density of the spins on $I$
at time $t$ given the entire row $x$ at zero, relative to their
marginal at $z$. This gives the kernel $k(x,z_I)$ on full rows.
Part (i) gives $0\le k\le2$ since $I$ fits in $C(1+L)$ patches.
It suffices to prove the claim for the finite closed $s$-neighbourhood
$I^s$, since increasing the conditioning set reduces the error.
Conditioning $x$ on $I^s$ gives the kernel $\bar k$ of
$E_{I^s}e^{-tH_R}E_I$. Use Lemma~\ref{mix:pins} with $U=I$ at
time $t$, pins on $I^s$ at zero, $V$ the rest of that row and
$D=s/2$. Off the exceptional set, $|k-\bar k|\le Ce^{-cs}\bar k$.
Both kernels are bounded by $2$ everywhere up to null sets.
Integration of the squared difference against the two independent
row laws proves \eqref{mix:hs}.

For (iii) we specialize the cutoffs and energy test of
\cite[proof of Proposition~6.5, steps 2--4]{PartEight} to two ends.
Let $X=J\setminus B$, $Z=J\setminus A$, $F=A\cap B$.
We may assume $X,Z$ nonempty. Use rows at times $0,T$, with $T$
to be chosen, writing a prime for the second row. For $S\subset J$
denote the joint density on $S,S'$ relative to independent copies
by $g_S$. Take $\ell$ twice the lattice time rounded up from
$C a_u(L)$, with $C$ large. For $T\ge\ell$,
\begin{equation}\label{mix:pair}
 |g_S-1|\le\eta,\qquad \eta=e^{-7(T-\ell)} .
\end{equation}
Indeed, given the spins on $S$ the density of the row at $\ell/2$
is bounded by $2$ by (i). Its centred $L^2$ norm is therefore at
most one. Use reversibility at the other end and the gap in between.
We take $\eta\le1/4$.

Let $\mathcal C$ be the union of the exceptional sets of
Lemma~\ref{mix:pins} for $U=X$, $V=Z$ and pins on $F$, for this
same choice in the second row, and for $U=X\cup X'$, $V=Z\cup Z'$
and pins on $F\cup F'$. Use $D=d/2$, and include the images under
row exchange. This event depends only on the two copies of $F$.
Write $\Pp_\otimes$ for independent rows. Uniformly in $T$, for
$f\in P_R(9)\cK_R$,
\begin{equation}\label{mix:rare}
 \E_\otimes[\one_{\mathcal C}|E_J f|^2]\le C e^{-c d}\|f\|^2 .
\end{equation}
In fact $g_J\ge3/4$ by \eqref{mix:pair}, and both factors inside
the expectation are determined on $J,J'$. Hence we can bound it by
$4/3$ times the expectation for the actual pair of rows, to which
\eqref{mix:bad} applies. For the exchanged events use the reflected
boxes in its proof, keeping $E_J f$ at time zero. Each such box
still meets a pin at time zero or $T$ and misses the row at negative
time used for the lift, so the same estimate holds.
Fix a sufficiently small $\nu>0$ so that the bound in
\eqref{mix:rare} is at most $e^{-4\nu d}\|f\|^2$ and each good log
cross ratio is at most $e^{-4\nu d}$, increasing the distance threshold
if needed. Let $G$ be the indicator that
$\Pp_\otimes(\mathcal C\mid\sigma_J)\le e^{-2\nu d}$.
It depends only on $F$, excludes the first row's exceptional set,
and $\|(1-G)E_J f\|\le e^{-\nu d}\|f\|$.

For a unit vector $w$ put
\[
 v=(E_J-E_B)(E_J-E_A)w,\qquad h=Gv .
\]
We have $E_B h=0$ and $\|E_A h\|\le C e^{-4\nu d}$. Indeed, on
$G=1$ the conditional law of $X,Z$ given $F$ differs from the product
of its marginals by a relative error at most $Ce^{-4\nu d}$.
Thus $\|G(E_AE_B-E_F)\|\le Ce^{-4\nu d}$ by conditional
Cauchy--Schwarz, and $E_F(E_J-E_A)=0$.

We use the two-excitation calculation of \cite[Lemma~6.4]{PartEight}.
Outside $\mathcal C$, factoring the law of $X,Z$ conditionally on
$F$ in each row and in the joint pair gives
\[
 g_J=(1+O(e^{-4\nu d}))\,\frac{g_Ag_B}{g_F},\qquad
 \frac{g_Ag_B}{g_F}
 =g_A+g_B-g_F+\frac{(g_A-g_F)(g_B-g_F)}{g_F}.
\]
Integrate against $\overline{h(\sigma_J)}h(\sigma'_J)$ under
$\Pp_\otimes$. The last fraction is $O(\eta^2)$ by \eqref{mix:pair}.
The first three terms on $\mathcal C^c$ contribute at most
$C(\|E_A h\|^2+\|E_B h\|^2)$ since the indicator depends only on
$F,F'$. On $\mathcal C$ the integral with $g_J$ is bounded in absolute
value by $2e^{-2\nu d}\|h\|^2$ by symmetry, the definition of $G$
and \eqref{mix:pair}. Hence
\[
 \|e^{-TH_R/2}h\|^2\le C(\eta^2+e^{-2\nu d}).
\]
Testing against $f$ gives
\[
 |\langle v,f\rangle|\le
 \left[e^{-\nu d}+ C e^{9T/2}
 \left(e^{-7(T-\ell)}+e^{-\nu d}\right)\right]\|f\|.
\]
Choose $T$ an even number of lattice steps close to $\nu d/10$,
and take $d\ge C a_u(L)$ so large that $\ell\le T/4$.
Since $7(3/4)>9/2$, the right side decays exponentially in $d$.
Duality proves \eqref{mix:ends}, completing Theorem~\ref{mix:main}.
\section{The local trace and the particle density}\label{trace:sec}

For an earlier use of separated excitations, local traces and
momentum counting in the odd sector on a torus, see
\cite[Appendix B, in particular Lemma B.3, Propositions B.4
and B.6 and Theorem B.7]{PartTwo}. Here we pass from the
whole line to one interval in a field. We need a
bound with leading constant one. A lower bound on the fraction
of a particle detected in a fixed box, with an unspecified constant,
would lose this information.

Take $0<a\le9$, put $P=P_R(a)$ and set
\[
 F_R(L,a)=\Tr(E_I P E_I),\qquad I=[0,L),\qquad
 B_u(L)=u^{-21/20}+\log(2+L).
\]
Intervals designate their lattice sites, $I^s$ is the closed
$s$-neighbourhood of $I$ (thus $[-s,L+s)$ for integer $s$
on the lattice), and we use integer lengths
$L\ge1$ here. Translations by integers give identical traces.
Write $\|\cdot\|_1,\|\cdot\|_2$ for trace and Hilbert--Schmidt
norms of operators. Though $E_I$ has finite rank for fixed $R$,
its rank grows too fast to estimate any error by it.
In the next two lemmas all constants and the threshold $R_0(u)$
are uniform in $0<a\le9$, the lengths and the overlap.

\begin{lemma}\label{trace:nuclear}
For all sufficiently small $u$, all $R\ge R_0(u)$ and every $L$,
\[
 \|P E_I\|_1\le \exp(C B_u(L)).
\]
\end{lemma}
\begin{proof}
Choose an integer $t=\lceil K B_u(L)\rceil$ with $K$ large.
The operator $A=e^{-tH_R}E_I$ has Hilbert--Schmidt norm at most
two by Theorem~\ref{mix:main}(ii), since its kernel is bounded
by two against probability measures. Consequently
$\|P E_I\|_2\le 2e^{9t}$ by spectral calculus. The same bound
holds with any interval in place of $I$ and $t$ increased according
to its length. In particular, for every integer $s\ge t$,
\[
 \|P E_{I^s}\|_2\le \exp(C B_u(L+2s+2)).
\]
With $E_s'=E_{I^s}$, telescope
\[
 P A=P E_t'A+\sum_{s=t}^\infty P E_{s+1}'(E_{s+1}'-E_s')A .
\]
The first term has trace norm at most $2\exp(C B_u(L+2t+2))$.
The $s$th summand has trace norm at most
$C\exp(C B_u(L+2s+4)-cs)$, by the Hilbert--Schmidt tail in
Theorem~\ref{mix:main}(ii). This is summable, with sum bounded
by $\exp(C'B_u(L))$. Conditional expectations onto the increasing
intervals tend strongly to the identity, identifying the sum.
Multiplying by $e^{tH_R}P$, of norm at most $e^{9t}$, proves the claim.
\end{proof}

\begin{lemma}\label{trace:sub}
For integer $d$ with $C B_u(L)\le d < L$,
\[
 F_R(2L-d,a)\le 2 F_R(L,a)+C e^{-cd}.
\]
\end{lemma}
\begin{proof}
Let $J$ be an interval of length $2L-d$ covered by a left interval
$A$ and a right interval $B$, each of length $L$. Put
$D=(E_J-E_A)(E_J-E_B)P$. Theorem~\ref{mix:main}(iii) gives
$\|D\|\le Ce^{-cd}$. Since $E_B\le E_J$, we have
$\|D\|_1\le\|E_J P\|_1$. Consequently
$\|D\|_2^2\le\|D\|\|D\|_1\le Ce^{-c'd}$ by Lemma~\ref{trace:nuclear},
increasing the required constant in the lower bound on $d$.
By orthogonality,
\[
 F_R(2L-d,a)=\|E_A P\|_2^2+\|(E_J-E_A)P\|_2^2.
\]
But $(E_J-E_A)P=(E_J-E_A)E_B P+D$, with the first summand
of norm at most $\|E_B P\|_2$ in Hilbert--Schmidt norm.
On squaring, the cross term is bounded by
$2\|E_B P\|_2\|D\|_2$, still exponentially small in $d$ by
Lemma~\ref{trace:nuclear}, again taking the constant large enough.
This proves the inequality without requiring $E_A$ and $E_B$ to commute.
\end{proof}

Write $H$ for the Hamiltonian of the continuum theory.
Let $m_j=m_j(u)$ run over the masses of its particles below $a$,
counted with multiplicity as in Theorem~\ref{main:airy}. By
\cite[Theorem 1.1(i)]{PartN} there are finitely many.
Put
\[
 \mathcal D_u(a)=\frac1\pi\sum_{m_j<a}\sqrt{a^2-m_j^2}.
\]
This counts momentum states per unit length below energy $a$.

\begin{lemma}\label{trace:lower}
For fixed $u$ and $a$ as above,
\[
 \mathcal D_u(a)\le
 \liminf_{L\to\infty}\limsup_{R\to\infty} L^{-1} F_R(L,a).
\]
\end{lemma}
\begin{proof}
We recall how local row projections are used on continuum vectors.
Take a Hilbert space ultraproduct of the row spaces along any
nonprincipal ultrafilter on the positive integers $R$, as in
\cite[Section 4]{PartTwo}, applied to the plane by
\cite[Proposition 3.1 and Sections 3.2 and 8]{PartFour}.
Reflection positivity embeds the
continuum Hilbert space isometrically there by representing a
bounded local functional at positive times by its conditional
expectation on row zero. Spatial translations by $x$ are represented
on this space by translations by lattice vectors tending to $x$.
Continuous functions of $H$ vanishing at infinity are represented by
the corresponding functions of $H_R$ (first for $e^{-tH}$,
$t>0$, then by uniform approximation). Thus the ultraproduct of
$P_R(a)$ fixes every continuum vector with energy support compactly
contained in $(0,a)$, by insertion of a continuous cutoff.
We use $E_I$ also for the ultraproduct of the row projections.

For every physical vector $v$, $E_{[-r,r)}v\to v$ in norm as
$r\to\infty$. Indeed, approximate by bounded local functionals as
above. For each of these, the conditional means given row zero
and given its part in $[-r,r)$ differ by a quantity tending to
zero in $L^2$, uniformly for large $R$ at this fixed $u$. This
follows from \cite[Proposition 6.4 and Theorem 7.7]{PartFour}
(the mixing estimate with pins near lines), applied with the inner
row interval pinned, the bounded space-time support at one end
and the rest of the row at the other. Use one line with fixed
thickness large enough to include the bounded support.
Only the fixed-$u$ assertion
is used here. Alternatively the good separator estimate in the
proof of Theorem~\ref{mix:main} applied to the bounded support
gives the same assertion, since the functional is bounded.

In particle copy $j$ use the realization on $L^2(\R,dp)$,
in which the energy is $\sqrt{m_j^2+p^2}$ and spatial translations
act by the characters $e^{ipx}$ (absorbing the positive density
of invariant measure into the wave function). Choose
$0<q_j<\sqrt{a^2-m_j^2}$. The translates of
$v_j=(2q_j)^{-1/2}\one_{[-q_j,q_j]}$ by
$x=k\pi/q_j$, $k\in\Z$, are orthonormal, also across the different
copies. Given $\eta>0$, choose $r$ so that each $v_j$ has squared
projection onto $[-r,r)$ at least $1-\eta$. For fixed $L$ take
all the indicated translates with $r+1\le x\le L-r-1$.
Their squared projections onto $I$ are at least $1-\eta$ by
inclusion, allowing the unit margin for lattice rounding.

For this finite orthonormal family the sum of these squared norms
is at most $\limsup_R F_R(L,a)$. Indeed one may orthonormalize
representatives at the lattice level since their Gram matrices
tend to the identity along the ultrafilter, and then apply the
Hilbert--Schmidt bound for $E_I P_R(a)$ to the family.
The number in each copy is $Lq_j/\pi+O_{r,q_j}(1)$ as $L\to\infty$.
Divide by $L$, take the lower limit, let $\eta$ decrease to zero
and let every $q_j$ increase to its endpoint.
\end{proof}

\begin{proposition}\label{trace:one}
Let $L_0=\lceil u^{-6/5}\rceil$. Uniformly for $0<a\le9$,
\[
 \mathcal D_u(a)\le
 \frac{\limsup_R F_R(L_0,a)+C e^{-c u^{-21/20}}}
 {L_0-O(u^{-21/20})}.
\]
\end{proposition}
\begin{proof}
Set $d_k=\lceil K(B_u(L_0)+k)\rceil$ and $L_{k+1}=2L_k-d_k$,
$k\ge0$. Since $L_k\le 2^kL_0$, a fixed large $K$ suffices
in Lemma~\ref{trace:sub}. Indeed
$2^{-k} L_k=L_0-\sum_{i<k}2^{-i-1}d_i=L_0-O(u^{-21/20})$,
so $d_k<L_k$ for all $k$ at small $u$. Iteration gives
\[
 2^{-k} F_R(L_k,a)\le F_R(L_0,a)+
 C\sum_{i<k}2^{-i-1}e^{-cd_i}.
\]
Take the upper limit in $R$ at fixed $k$ and use
Lemma~\ref{trace:lower} along these lengths.
\end{proof}
\section{Counting the low strip energies}\label{strip:section}

Let $W_R$ be the strip half-width and $N$ the number of active sites
per row, $|N-2W_RR|\le1$. Fix plus spins at both sides.
Use the transfer matrix $\widehat T_u$ of \cite[Section 2]{PartP}.
If its eigenvalues in decreasing order are $\tau_0>\tau_1\ge\cdots$,
write $E_i=-R\log(\tau_i/\tau_0)$ and
$N_{W_R,R}(a)=\#\{i\ge1:E_i\le a\}$, counting multiplicity.
Thus the strip vacuum is omitted. Put $\epsilon=u^{2/3}$ and
let $W_R\to W$ as $R\to\infty$ at fixed $u$. Write $L=2W$ and
$D=L u^{1/3}$. We assume $L\asymp u^{-6/5}$ with fixed comparison
constants. In particular $u^{-9/8}\le 2W_R\le4u^{-5/4}$ for small
$u$ and then large $R$.

\begin{theorem}\label{strip:count}
For every fixed real $b$, every such $L=L(u)$, every sequence
$W_R\to L/2$ at fixed $u$ and every choice of integers
$N=N_R$ with $|N_R-2W_R R|\le1$ (suppressed in the notation),
\begin{equation}\label{strip:bound}
 \limsup_{u\downarrow0}\limsup_{R\to\infty}
 \frac{N_{W_R,R}(\mu+b\epsilon)}{D}
 \ \le\ \frac{2\sqrt{\kappa}}{\pi}
       \sum_{j\ge1}\sqrt{(b-\lambda_j)_+}.
\end{equation}
Moreover $N_{W_R,R}(9)\le C L^2$ for small $u$ and
all sufficiently large $R$, with threshold allowed to depend on
$u$ and the width sequence.
\end{theorem}

\begin{proof}
We use the estimates of \cite[Section 2]{PartP} at the quadratic
form level, keeping the dimension of the trial space. First, the
vacuum bound $\tau_0\ge1$ and Lemma 2.3(ii)--(iii) there with
$\alpha=20$ give
\begin{equation}\label{strip:dom}
 E_i\ge \tfrac{19}{20}E_i^0-C(u+u^2L),
\end{equation}
by eigenvalue monotonicity, where $E_i^0$ are the ordered eigenvalues
of the zero-field Hamiltonian $H_0$. By Lemma 2.2 there, these are
sums of even numbers of distinct one-fermion energies, each at least
$\kappa_R\to\kappa$. A bounded interval contains $O(L)$ one-fermion
energies by the dispersion and spacing bounds. Only two fermions
can contribute to the positive count at $9$ in
\eqref{strip:dom}. This proves the coarse bound.

\paragraph{Reduction preserving dimension.}
Let $F$ be the span of all eigenvectors with $E_i\le\mu+b\epsilon$,
including the vacuum, intersected with the orthogonal complement
of the \emph{zero-field} vacuum. Codimension alone gives $\dim F\ge N_{W_R,R}(\mu+b\epsilon)$.
On $F$,
\[
 R\langle\psi,(I-\widehat T_u)\psi\rangle
 \le (\mu+b\epsilon)\|\psi\|^2,
\]
since $\tau_0\ge1$ and $1-e^{-x}\le x$.

Use $X=\chi_1(H_0)P_2$, $Y=\chi_2(H_0)P_2+P_{\ge4}$ from the proof
of \cite[Lemma 2.4]{PartP}, and put $v=X\psi$. The projections are
onto the two-fermion and the at-least-four-fermion sectors,
respectively. The two smooth cutoffs
have squares summing to one, with $\chi_1=1$ up to $1.2\mu$ and
$\chi_1=0$ from $1.4\mu$ onwards. Thus
$\|v\|^2+\|Y\psi\|^2=\|\psi\|^2$.
Retaining the vector dependence before the final infimum in that proof gives
\begin{align}
 R\langle\psi,(I-\widehat T_u)\psi\rangle
 &\ge 1.05\mu\|Y\psi\|^2+\langle v,(H_0+2\mathsf M_0u d)v\rangle
      -e_R\|\psi\|^2,\label{strip:low}\\
 d&=|j_2-j_1|/R,\qquad
 e_R=C(u+u^2L)\log(1/u)+o_R(1).\notag
\end{align}
Here $j_1,j_2$ are the two wall positions. To specify the use of
the estimates, the high block retains $1.05\mu\|Y\psi\|^2$ after
absorption of the two cross terms in Lemma 2.4. The bulk resolvent
cost on $\eta_R(H_0)v$ is bounded by $Cu^2L\log(1/u)\|v\|^2$ by
Lemmas 2.7(iii) and 2.8 since $|\eta_R|\le1$. The collar errors in
Lemma 2.4 and the double commutator in Lemma 2.7(ii) cost at most
$Cu\log(1/u)\|\psi\|^2$. Finally Lemma 2.6(iii) replaces the
compressed $-uV_{\mathrm{bulk}}$ by $2\mathsf M_0u d$, within the
stated error. All these bounds apply to arbitrary vectors in their
respective spaces. For clarity about the varying widths, the
finite-$R$ bounds used here in \cite[Section 2]{PartP} use the actual
half-width $W_R$. The Taylor and compression remainders there are
$O(u^2W_R^2R^{-3/4}+uW_R R^{-7/8})$, and the bulk magnetization
remainder is $O(uW_R|R^{1/8}\mathsf m_{R,0}-\mathsf M_0|)$.
They vanish at fixed $u$. The mode estimates requiring the lowest
one-fermion energy to exceed $\kappa$ eventually still hold, since
$Rk_1\ge\pi R/(2N)$ stays bounded away from zero at fixed $L$.

Indeed one may take $W'=N/(2R)$ in those proofs, since only
$N$ enters the strip matrix. Eventually $L/4\le W'\le L$.
In Lemma~2.6(iii) only the reflection sum has a width-dependent
error, the other estimates being uniform by Schur's test and
Parseval. Lemma~2.7(ii) uses fixed smooth cutoffs, and in
Lemma~2.7(iii) the geometric ratio in Term~1 is bounded by
\[
 \frac{\cosh(1.8\kappa/R)-\cosh(\kappa_R/R)}
      {\cosh(1.9\kappa/R)-\cosh(\kappa_R/R)}<0.90
\]
for large $R$. The uniform shell estimates leave only the
factor $O(L)$ from Cauchy--Schwarz over the bulk.

In Lemma~2.8, in its notation, take $A=C_*L\ge c_1(2W')$
and use $A^{-1}$ for its short-time cutoff. This is allowed
by Lemma~2.3(iv) since $R^{1/8}\mathsf m_{R,0}$ stays bounded
and enlarging $c_1$ preserves the two-sided bound.
Use blocks of $\lceil\ell R\rceil$ sites, only the last
possibly shorter. Rounding down $\ell R$ in the long-time
tail costs at most a factor $e^{4\kappa_R/R}$.
The contour bound in Step~3 is uniform by Lemma~2.2(ii),
since the factor $(W'R)^{-1}$ cancels the width in the shell
counts. Thus $\|M'\|\le CA^{3/4}u^{30}\le u^{25}$, and
Steps~1--3 give $O(L\ell)$ uniformly as required.

Let $A_R=R^2(\mathcal L_N^{(1)}+\mathcal L_N^{(2)})$, with the two
copies of the discrete Robin Laplacian of \cite[Lemma 2.2]{PartP}
acting on the two wall coordinates. Fix $0<\delta<1/2$.
Use the second partition $X_0,Y_0$ from the proof of Lemma 2.7(i)
there, functions of $A_R$ supported respectively on $[0,2\delta^2]$
and $[\delta^2,\infty)$ with squares summing to one. Its localization
error in \eqref{strip:low} is $O_\delta(u)\|v\|^2$ by the
commutator estimate in that proof. On $Y_0v$ one has
$H_0\ge\mu+c_\delta$ for large $R$, $c_\delta>0$, and $d\ge0$.
On $w=X_0v$, the low momentum dispersion bound in the same proof gives
$H_0\ge\mu+a A_R/\kappa-o_R(1)$ in form sense, with
$a=1-2\delta^2/\kappa^2$. Combining, for some $\gamma_\delta>0$,
\begin{equation}\label{strip:inject}
 \langle w,(a A_R/\kappa+2\mathsf M_0u d)w\rangle
 +\gamma_\delta(\|\psi\|^2-\|w\|^2)
 \le (b\epsilon+e_R+C_\delta u+o_R(1))\|\psi\|^2 .
\end{equation}
The error after taking $R\to\infty$ is $o(\epsilon)$ uniformly in
$L$ at fixed $\delta$. The right coefficient is strictly below
$\gamma_\delta$. Thus $\psi\mapsto w$ is injective on $F$ and the same
coefficient bounds the Rayleigh quotients on its image, by moving the
term in parentheses to the right.

\paragraph{Continuum triangle.}
At fixed $u,L$ use the isometry sending each normalized lattice
one-fermion mode to the continuum mode of the same index and taking
its exterior square. Only a bounded set of indices at fixed $L$ is
needed, whether or not a mode crosses a cutoff. By \cite[Lemma
2.2(iii)]{PartP}, the limiting wavenumbers $p_m$ solve
$Lp_m+\arctan(p_m/\kappa)=m\pi$. The proof applies unchanged to
$N/R\to L$ since the quantization equation uses $N k_m=(N/R)(Rk_m)$.
Thus $A_R$ converges in these coordinates to half the sum
of the one-dimensional Laplacians, Robin at zero with derivative
$\kappa$ times the value, Dirichlet at $L$. The matrix entries of $d$
converge by the same eigenfunction convergence and Riemann sums.
These are finite matrices, so all form errors are $o_R(1)$ on unit
vectors. We use the triangle and centre and relative coordinates
of \cite[proof of Lemma 2.7(i)]{PartP}, now retaining the centre
kinetic energy to count its modes.
Restrict the antisymmetric functions to $x_1<x_2$, multiplying
by $\sqrt2$ for the norm. Keep the zero trace on the diagonal, drop
the nonnegative Robin term and relax the Dirichlet condition at $L$.
Make the unitary change of variables
\[
 s=u^{1/3}(x_1+x_2)/2,\qquad y=u^{1/3}(x_2-x_1).
\]
Dividing the form by $\epsilon$ now gives
\[
 q(g)=\int_{\mathcal T_D}\left(
 \frac a{4\kappa}|\partial_s g|^2+\frac a\kappa|\partial_y g|^2+
 2\mathsf M_0 y |g|^2\right)\,ds\,dy,\qquad
 \mathcal T_D=\{0<y<D,\ y/2<s<D-y/2\}.
\]
Its domain is $H^1(\mathcal T_D)$ with zero trace on $y=0$.
For any $\eta>0$, small $u$ and then large $R$, min--max bounds the
desired count by the number of eigenvalues of $q$ at most $b+\eta$.

\paragraph{Counting without differentiating a moving boundary.}
Choose $H>0$ fixed with $2\mathsf M_0H>b+\eta$ and take $D>H$.
Impose a Neumann cut at $y=H$. The upper piece contributes nothing.
Below it, Neumann cuts at $s=H/2,D-H/2$ leave two fixed end
triangles and a rectangle of length $D-H$ and height $H$.
The enlarged form domain can only increase the count. The triangles
give $O_{H,b,\eta,\delta}(1)$ eigenvalues by compactness.
Write $\nu_j(H)$ for the eigenvalues of
$-(a/\kappa)\partial_y^2+2\mathsf M_0 y$ on $(0,H)$ with Dirichlet
condition at zero and Neumann at $H$. Separation of variables on the
rectangle gives exactly
\[
 \nu_j(H)+\frac{a\pi^2 k^2}{4\kappa(D-H)^2},
 \qquad j\ge1,\quad k=0,1,\ldots .
\]
For fixed $H$, division by $D$ followed by the two upper limits
therefore gives a bound
\[
 \frac{2\sqrt{\kappa/a}}{\pi}\sum_{j\ge1}
                 \sqrt{(b+\eta-\nu_j(H))_+}.
\]

As $H\to\infty$ each $\nu_j(H)$ converges to $a^{1/3}\lambda_j$.
Indeed compactly supported trial spaces give the upper limit by
min--max and Airy scaling. For the lower limit take the first $j$
orthonormal eigenfunctions along a subsequence realizing the lower
limit. Their bounded energies give local $H^1$ bounds and squared
$L^2$ tails beyond $K$ at most $C_j/K$. Thus a subsequence converges
strongly in $L^2$ after extension by zero for this norm only.
The limits are orthonormal with trace zero at the origin. Lower
semicontinuity on each fixed interval, then exhaustion, bounds the
half-line Rayleigh quotient of every nonzero combination by the lower limit
of $\nu_j(H)$. This proves convergence. Taking one fixed index with
$a^{1/3}\lambda_j>b+\eta$ also bounds the number of contributing
terms uniformly for large $H$. Let $H\to\infty$, then $\eta,\delta$
decrease to zero. Continuity of the resulting locally finite sum
proves \eqref{strip:bound}, including at the Airy thresholds.
\end{proof}
\section{From the interval to a strip}\label{cmp:sec}

Let $L_0=\lceil u^{-6/5}\rceil$ as above and set
$D_0=\lceil u^{-11/10}\rceil$. Enclose $I=[0,L_0)$ in the strip
whose active sites in each row are in $[-D_0,L_0+D_0)$ and whose
two neighbouring columns have spins fixed to plus. Its width is
$L=2W=L_0+2D_0$. Denote by $H^+$ the Hamiltonian on the strip
row with its stationary law. Its spectrum is the one of
Section~\ref{strip:section}. Indeed conjugating the normalized
symmetric transfer by the positive ground state gives the
reversible Markov transfer, and the two symmetric forms of the
transfer in \cite[Section 2]{PartP} are isospectral.

\begin{proposition}\label{cmp:trace}
For fixed $b>0$ and $\eta>0$, put $\epsilon=u^{2/3}$ and
$a=\mu+b\epsilon$. Then
\[
 F_R(L_0,a)\le 1+N_{W,R}(a+\eta\epsilon)+r_{b,\eta}(u),
\]
where $r_{b,\eta}(u)\to0$ as $u\downarrow0$, for all sufficiently
small $u>0$ and every $R\ge R_0(u,b,\eta)$.
\end{proposition}
\begin{proof}
Choose $s=\lceil K\log(2+L)\rceil$ with $K$ sufficiently large.
First we claim $\Tr e^{-s H^+}\le C$. By \eqref{strip:dom}
and the free spectrum, enlarging the sum from even to all subsets,
\[
 \Tr e^{-sH^+}\le e^{Cs(u+u^2 L)}
   \prod_{m=1}^{N+1}\big(1+e^{-19s\varepsilon_m/20}\big),
\]
where $\varepsilon_m$ are the one-fermion energies at zero field.
By \cite[Lemma 2.2(ii)]{PartP} they satisfy
$\varepsilon_m\ge c(1+m/L)$. Indeed $\varepsilon_m/R$ is bounded
and $\cosh(\varepsilon_m/R)-1\ge c(R^{-2}+k_m^2)$ with
$k_m\ge cm/(LR)$. Thus the product is at most
$\exp(CLe^{-c's})$ for $s\ge1$, and $s(u+u^2 L)\to0$.

For each of the two laws, use the isometry from the Euclidean space
indexed by configurations of $I$ to its row space that sends each
coordinate vector to the corresponding indicator divided by the
square root of its probability. Denote these isometries by $J$ and
$J^+$, so $JJ^*=E_I$ on the whole row. For an integer
$t=\lceil K' B_u(L_0)\rceil$ with $K'$ sufficiently large, set
\[
 A_t=J^*e^{-tH_R}J,\qquad B_t=(J^+)^*e^{-tH^+}J^+.
\]
We claim
\begin{equation}\label{cmp:error}
 |\Tr(A_t-B_t)|+\|A_t-B_t\|\le Ce^{-cD_0}.
\end{equation}
Indeed each matrix entry is the probability of two configurations
on $I$ at times $0,t$, divided by the geometric mean of their
marginal probabilities. This pair of intervals is covered by
$C(L_0+1)$ unit squares, at distance at least $D_0$ from both fixed
columns. By Theorem~\ref{mix:main}(i) the joint probabilities and
the marginals change by relative errors of at most $Ce^{-cD_0}$.
First fix finite pieces of those columns to plus, then increase
the pieces to the whole columns. For fixed $R$ the limiting law
inside the strip is unique by strict positivity of its finite
transfer matrix and the nearest-neighbor Gibbs property.
This proves $|(A_t-B_t)_{ij}|\le Ce^{-cD_0}(A_t)_{ij}$ entrywise.
Testing on coordinatewise absolute values gives the operator bound
since $\|A_t\|\le1$. Summing the diagonal gives the trace bound
since $\Tr A_t\le2$, by the two-interval density estimate
of Theorem~\ref{mix:main}(i) at separation $t$.

Let $a'=a+\eta\epsilon\le9$ and let $Q$ project onto the span of
the images under $(J^+)^*$ of strip eigenvectors of energy at most
$a'$, including the vacuum. Its rank $r$ is at most
$1+N_{W,R}(a')\le C L^2$. By \eqref{cmp:error},
\begin{align*}
 \Tr((1-Q)A_t)
 &\le \Tr((1-Q)B_t)+C(1+r)e^{-cD_0}\\
 &\le C e^{-(t-s)a'}+C(1+r)e^{-cD_0}.
\end{align*}
Indeed the low strip eigenvectors contribute zero and the remaining
ones contribute at most their full heat trace, bounded using the
claim at time $s$. As $0\le J^*P_R(a)J\le1$ and also
$J^*P_R(a)J\le e^{ta}A_t$, we have
\[
 F_R(L_0,a)\le r+e^{ta}\Tr((1-Q)A_t).
\]
The second term tends to zero since $(a'-a)t$ dominates $9s$ and
$D_0/t\to\infty$. This proves the proposition.
\end{proof}

\section{Identifying every fixed mass}\label{finish}

\begin{proof}[Proof of Theorem~\ref{main:airy}]
For every fixed $b>0$ we obtain
\begin{equation}\label{finish:bound}
 \limsup_{u\downarrow0} u^{-1/3}\mathcal D_u(\mu+b u^{2/3})
 \ \le\ \frac{2\sqrt{\kappa}}{\pi}\sum_{j\ge1}
                       \sqrt{(b-\lambda_j)_+}.
\end{equation}
Indeed combine Propositions~\ref{trace:one} and~\ref{cmp:trace}
with Theorem~\ref{strip:count} at $b+\eta$.
Both the strip width and the denominator of Proposition~\ref{trace:one}
are asymptotic to $L_0$, and $L_0u^{1/3}\to\infty$.
Now let $\eta$ decrease to zero. The sum is locally finite and continuous.

By \cite[Theorem 1.1(v)]{PartN}, each fixed $j$ has
$\limsup_{u\downarrow0}(m_j(u)-\mu)/u^{2/3}\le\lambda_j$.
Thus for each $j$ with $\lambda_j<b$, its contribution to the
left-hand expression before the upper limit has lower limit at least
$2\sqrt{\kappa}\sqrt{b-\lambda_j}/\pi$, since $2\mu=4\kappa$.
These finitely many terms already exhaust the upper bound.
If the lower limit of the scaled shift at any fixed $j$ were smaller
than $\lambda_j$, choose $b>\lambda_j$ and take a subsequence with
the shift bounded below $\lambda_j$ by a fixed positive margin.
Its contribution would be strictly larger in the limit, contradicting
\eqref{finish:bound}. This proves the formula, and equality in the
density limit as well.

The Airy zeros are simple and strictly ordered. Applying the formula
also to the next index separates every fixed initial segment from
the remaining masses for sufficiently small $u$. Counting below
two fixed scaled endpoints off the Airy levels gives the interval
assertion by subtraction, since some fixed index has limiting
shift larger than both endpoints.
\end{proof}

The argument counts particles even when the vacuum-to-particle
matrix element of the spin field vanishes. It leaves open the individual spectral
weights and the finer corrections to the masses, as well as the
regime in which the index grows with decreasing field.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}